\documentclass[11pt,letterpaper]{article}
\usepackage[margin=1.07in,top=1.02in,bottom=1.05in,headheight=15pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm,mathpazo,microtype,booktabs,xcolor,fancyhdr,tikz,hyperref}
\definecolor{navy}{HTML}{133450}
\definecolor{pine}{HTML}{006A63}
\definecolor{clay}{HTML}{963B20}
\definecolor{graytext}{HTML}{465768}
\hypersetup{colorlinks=true,linkcolor=navy,citecolor=pine,urlcolor=pine,
pdftitle={How many labels measure refitting?},
pdfauthor={Kunal Tyagi},pdfsubject={Passive samples and chosen responses under moment bounds}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Pp}{\mathbb P}
\newcommand{\ind}{\mathbf 1}

\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newcommand{\smallhead}[1]{\par\smallskip\noindent{\color{pine}\textbf{#1}}\enspace}
\newcommand{\R}{\mathbb R}

\newcommand{\op}{\mathrm{op}}

\newcommand{\kl}{\mathrm{KL}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\T}{\mathsf T}
\newcommand{\rank}{\operatorname{rank}}

\newcommand{\sign}{\operatorname{sign}}
\newcommand{\ee}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\NA}{N_{\rm fixed}}
\newcommand{\AD}{N_{\rm adapt}}
\newcommand{\Va}{\operatorname{Var}}
\newcommand{\TV}{\operatorname{TV}}
\begin{document}\thispagestyle{empty}
\begin{center}
{\color{navy}\LARGE\bfseries How many labels measure refitting?\par}
\vspace{.44em}
{\large Passive samples and chosen responses under moment bounds\par}
\vspace{.55em}
Kunal Tyagi \quad {\small\href{mailto:hello.jay.tyagi@gmail.com}{hello.jay.tyagi@gmail.com}}\par\smallskip
{\small 1 January 2027}
\end{center}

\begin{abstract}
Suppose the finite input marginal, input--response cross moment and response second moment of a linear regression are known. How many labels determine the expected minimum training loss on $k$ fresh examples, expressed as a fraction of the best population loss? Assume the normalized residual has absolute $q$th moment at most two. For each fixed $q>2$, we characterize the worst-case cost of ordinary independent samples and of fixed lists of chosen inputs in every dimension. For adaptive choices a square root of a logarithm separates the bounds on one term. Under a fourth-moment bound alone the one-dimensional passive cost at accuracy $\epsilon$ is of order $\min\{\sqrt k/\epsilon^2,\epsilon^{-4}\}$, while chosen labels cost order $\epsilon^{-2}$. Higher dimensions introduce a second cost from repeated observations on a shared coordinate. A pair estimator uses the product of two residual scales to control its bias and variance. The lower bounds preserve both marginals and all second moments. We give polynomial unlabeled budgets when the population predictor and its loss are available, and upper bounds for centered ridge and stable prediction.
\end{abstract}

\section{Two label experiments}\label{sec:setup}

A data holder publishes the input distribution, the coefficients of the population least-squares fit and the second moments. These disclosures fix the population optimum. They leave a different question unresolved. If a new batch trains its own linear predictor, what fraction of the population residual will remain on that same batch?

A misspecified conditional mean leaves a systematic residual that can interact across two sample positions. Its contribution depends on the leverage of the two rows in a random design. Heteroscedasticity affects the diagonal even when the conditional mean is exactly linear. Our lower bounds separate these effects.

The companion paper \cite{companion} studies this question when one can request exact scalar averages of the joint law. Here the observations are individual labels. An estimator seeing ordinary examples must sometimes wait for an input on which a small change in the mean response has a large effect on the fit. An estimator allowed to choose the input can examine such a location directly. We quantify this difference without assuming access to a sample weighted by its unknown residual.

\subsection{Definitions}

Let $(X,Y)$ have an arbitrary finite law on $\R^d\times\R$. For $k\ge2$ define
\[
 L=\min_\beta\E(Y-X^\T\beta)^2>0,\qquad
 R_k=\frac1L \E\min_\beta\frac1k\sum_{i=1}^k(Y_i-X_i^\T\beta)^2.
\]
The expectation uses $k$ independent draws, counting repetitions. The fitted parameters may depend on the entire batch. Our target averages over all possible batches and is a deterministic number. The loss is evaluated on the rows used to fit. Section~\ref{s:practical} derives a separate test-risk comparison under a stability hypothesis.

The statistician knows $k$, the entire input marginal on its positive-probability support $\mathcal X$, the vector $\E XY$ and the scalar $\E Y^2$. These determine the minimum-norm population solution $\beta_*$ and $L$. Put
\[
 e=\frac{Y-X^\T\beta_*}{\sqrt L},\qquad
 p_x=\Pp(X=x),\qquad h=\min(d,k).
\]
In particular $\E Xe=0$ and $\E e^2=1$. For a fixed real $q>2$, let $\mathcal P_q$ consist of these laws with
$\E|e|^q\le2$. This is a scale-free residual assumption. It permits a very small positive $L$. It also permits unbounded conditional moments across the class even though each individual law has finite support.

A \emph{passive} observation is an iid pair. A \emph{chosen} observation returns one fresh response conditional on any specified input in $\mathcal X$. Repeated calls at the same input are independent. The chosen experiment allows adaptation. A procedure may randomize in either model. Let $n_{\rm pass}$ and $n_{\rm choose}$ denote the least worst-case label caps giving absolute error at most $\epsilon$ with probability at least $2/3$ on every law in the indicated class. Processing the disclosed design, including summing over its possible batches, is free in these label counts.

\subsection{The rates}

\begin{theorem}[Fourth moment]\label{th:four}
For $\mathcal P_4$, uniformly in $d\ge1$, $k\ge2$ and sufficiently small $\epsilon>0$,
\[
 n_{\rm pass}\asymp
 \min\left\{\frac{\sqrt k}{\epsilon^2},\frac1{\epsilon^4}\right\}
 +\min\left\{\frac{\sqrt k}{\epsilon},\frac{\sqrt h}{\epsilon^2}\right\}.
\]
In one dimension, $n_{\rm choose}\asymp\epsilon^{-2}$. If we additionally require
$\E[e^2\mid X]\le2$ almost surely, the passive rate in all dimensions becomes
\[
 n_{\rm pass}\asymp\epsilon^{-2}+\sqrt h/\epsilon .
\]
This last rate already holds for $e\in\{-1,1\}$.
\end{theorem}

The first term in the fourth-moment formula continues growing with $k$ even for $d=1$. It saturates at $k=\epsilon^{-4}$. For instance, taking $k$ above that scale in one dimension gives a quadratic separation in the required number of labels. In the additional conditional-second-moment class, the distinction between $d$ and $k$ enters only through $h$. A bound on unconditional kurtosis alone cannot give this simpler formula.

\begin{theorem}[Passive moment law]\label{th:pass}
Fix $q>2$ and let $\tau=q/(q-2)$. Define
\begin{align*}
 A_q&=\min\{ k^{2/q}\epsilon^{-2},\epsilon^{-2\tau}\},\\
 C_q&=\begin{cases}
 \min\{\sqrt h\,\epsilon^{-\tau},\sqrt k\,\epsilon^{-\tau/2}\},&2<q\le4,\\[2pt]
 \min\{\sqrt h\,\epsilon^{-\tau},\sqrt h\,(k/h)^{2/q}\epsilon^{-1}\},&q\ge4.
 \end{cases}
\end{align*}
The two expressions for $C_q$ agree at four. For $0<\epsilon\le\epsilon_0(q)$,
\[
 n_{\rm pass}(\mathcal P_q)\asymp_q \epsilon^{-\tau}+ A_q+C_q.
\]
The constants are independent of $d,k$ and support size. All lower bounds hold with $\|X\|\le1$, $|Y|\le1$, $\beta_*=0$, both full marginals disclosed and all moments of degree at most two fixed across the alternatives.
\end{theorem}

\begin{theorem}[Chosen labels]\label{th:active}
Use Theorem~\ref{th:pass}'s conventions. Write $\NA$ for the chosen cost when the entire input list precedes all labels, allowing arbitrary correlated lists. Write $\AD=n_{\rm choose}$ for the unrestricted adaptive cost. Put $\lambda=\tau/(1+\tau)$ and $D=(h/k)\ee^{-\tau}$. Then
\begin{equation}\label{e:fixed}
 \NA\asymp_q
 D+\min\{h^{2/q}\ee^{-2},\ee^{-2\tau}\}
  +\min\{h/\ee,\sqrt h\,\ee^{-\max(1,\tau/2)}\}.
\end{equation}
For $F=D+\ee^{-2}+\min\{\ee^{-\tau},(h/\ee)^\lambda\}$,
\begin{equation}\label{e:adapt}
 F+\frac{\sqrt h}{\ee\sqrt{\log(2+\ee\sqrt h)}}\ \lesssim_q\
 \AD\ \lesssim_q\ F+\frac{\sqrt h}{\ee}.
\end{equation}
Three rounds suffice for the adaptive upper bound. Two suffice at $q\ge4$ or $h\ge\ee^{-\tau}$. In dimension one both costs are of order $\epsilon^{-2}+k^{-1}\epsilon^{-\tau}$. The lower bounds preserve the disclosures of Theorem~\ref{th:pass}.
\end{theorem}

Section~\ref{sec:choice} gives the simple one-dimensional result and the direct fourth-moment design. The appendix incorporates the higher-dimensional arguments of~\cite{chosen}, including the proofs for $2<q<4$. The overlap is intentional. These are the same chosen-label bounds, stated here to allow a complete comparison to passive observations.

These are worst-case laws at each parameter choice. The hard distributions may depend on the requested batch size and accuracy. In particular, the label count need not increase with $k$ for any given distribution. A fixed list uses only the disclosure and independent randomness.

\smallhead{Reading the three passive costs.}
The term $\epsilon^{-\tau}$ comes from heteroscedasticity at high leverage. The single-index term $A_q$ measures the interaction between ordinary and rare observations, saturating at $k=\epsilon^{-2\tau}$. The repeated-pair term $C_q$ reflects collisions among $h$ possible coordinates. At $q=4$ the conditional second moment first has a uniformly bounded square in expectation by Jensen. Below four each finite law still has a fourth moment, but there is no such uniform bound.

\smallhead{Confidence.}
For any $0<\delta<1/2$, run an odd number $r\ge18\log(1/\delta)$ of independent copies and take their median. An inaccurate median requires at least half the copies to fail. Hoeffding's inequality bounds this event by $\exp(-r/18)$. This argument uses the success guarantee for each copy and allows truncation bias. Running corresponding rounds in parallel preserves the number of rounds.

\section{Connections and distinctions}

Mallows' $C_p$~\cite{mallows} and Efron's covariance penalties~\cite{efron} relate fitted performance to prediction. The random-design distinction of Rosset and Tibshirani~\cite{rt} matters here because the fitting batch is random. White's heteroskedasticity-consistent covariance estimator~\cite{white} and the model-robust viewpoint of Buja et al.~\cite{buja} motivate treating the population slope as a functional of the joint law. Our question concerns the label cost of a finite-batch loss, separate from inference on that slope.

Kong and Valiant \cite{kong} estimate the population fraction of variance explained by linear prediction from sublinear samples, building on variance estimation results including Dicker \cite{dicker}. Their known-covariance estimate uses products of responses on distinct examples. Bogdanov and Taschin \cite{bog} compare chosen evaluations and random examples for the squared linear projection on a Boolean cube. Under a fourth-moment bound, their Table~1 gives $O(\epsilon^{-2}\log^3(1/\epsilon))$ chosen evaluations and $\Theta(\epsilon^{-2}+\sqrt d/\epsilon)$ random examples. The latter rate resembles Theorem~\ref{th:four} under a conditional bound. For the batch statistic a fourth moment alone allows a larger passive cost even in a single dimension. Our statistic depends on the optimizer of a random finite batch even after the best population predictor and the population loss have been given. There is no restriction here to a product input distribution, a deterministic response or a well-specified linear conditional mean.

Active regression \cite{chen,vol} uses selected labels to find a good predictor on a given design. Active testing \cite{koss} evaluates a fixed model. Here a new fit occurs inside the expectation. We need neither the coefficients on a particular sample nor the ability to query aggregate measurements of the paired law. Choosing a label means specifying its input before seeing the response.

The conditional-moment rate in Theorem~\ref{th:four} also appears in the revised companion~\cite{companion}, using the sign family of Lemma~\ref{lem:family} below. The unconditional moment class permits rare inputs with far larger conditional second moments. The positive interaction operator and its trace bound come from the companion manuscript \cite{companion}. We include their short derivation for completeness. The remaining problem involves a linear expectation and a quadratic functional of conditional means. Pairwise unbiased estimation and its variance decomposition are standard \cite{hoeff}. The principal issue is how three constraints on this particular operator interact with conditional response moments. A product cutoff keeps pairs of very unequal residual scales when their combined effect matters. The converse uses rare observations that alter a fitted direction while another part of the design enforces the population normal equations.

\section{From fitted residuals to a kernel}\label{sec:kernel}

For a fresh design matrix $D$ with $k$ input rows, let $H=D(D^\T D)^\dagger D^\T$ be its least-squares projection. Define the disclosed quantities
\[
 a(x)=\E[H_{11}\mid X_1=x],\qquad
 K_{xz}=(k-1)\sqrt{p_xp_z}\,\E[H_{12}\mid X_1=x,X_2=z]
\]
and the unknown vector $v_x=\sqrt{p_x}\,\E[e\mid X=x]$. Set
$B(x,z)=K_{xz}/\sqrt{p_xp_z}$.

\begin{lemma}[Interaction between two distinct positions {\cite{companion}}]\label{lem:kernel}
One has
\begin{gather}
 R_k=1-\E[a(X)e^2]-v^\T K v,\qquad \|v\|\le1,\label{eq:decomp}\\
 0\preceq K\preceq I,\qquad K_{xx}\le (k-1)p_x/2,\qquad
 \tr K\le h,\qquad \E a(X)\le h/k.\label{eq:kern}
\end{gather}
In particular $\sum_z K_{xz}^2\le K_{xx}$ and $\sum_{xz}K_{xz}^2\le h$.
\end{lemma}

\begin{proof}
Fit the normalized residuals after centering at $\beta_*$. The mean empirical gain over this predictor is the expectation of the residual quadratic form in $H$ divided by $k$. Expanding it and using conditional independence at distinct positions gives \eqref{eq:decomp}, including when the two input values happen to coincide. Conditional Jensen proves the norm bound. For any deterministic response $u_x/\sqrt{p_x}$ the same gain against zero cannot exceed $\|u\|^2$, hence $\diag(a)+K\preceq I$. Also $0\le a\le1$ and $\E a(X)=\E\tr(H)/k\le h/k$.

For positivity first add $\lambda I$, $\lambda>0$, inside the inverse defining the hat matrix. Fix the other $k-2$ inputs and set $G=(\lambda I+\sum_{i=3}^kX_i X_i^\T)^{-1}$. With $s=x^\T Gx$, $t=z^\T Gz$ and $c=x^\T Gz$, the rank-two inverse formula gives
\[
 H_{12}(x,z)=\frac{c}{(1+s)(1+t)-c^2}
 =\sum_{j\ge0}\frac{c^{2j+1}}{(1+s)^{j+1}(1+t)^{j+1}}.
\]
Here $H$ temporarily denotes the regularized hat matrix. Each summand is a Gram kernel of rescaled tensor powers of $G^{1/2}x$. The series converges by $c^2\le st$. Thus the off-position kernel is positive semidefinite after expectation and diagonal rescaling. At identical inputs the entry is $s/(1+2s)\le1/2$, at most the leverage $s/(1+s)$ of a single copy with the same background. Averaging gives both the diagonal bound and $\tr K\le d$, since the final trace comparison is with the expected sum of the leverages in a batch of $k-1$ rows. Summing the diagonal bound also gives $\tr K\le(k-1)/2$. Take $\lambda\downarrow0$ on the finite support to recover the stated matrices. The last two inequalities follow by $K^2\preceq K$.
\end{proof}

\section{Ordinary samples}\label{sec:passive}

Write $D_0=\E[a(X)e^2]$ and $Q=v^\T K v$. Estimate them separately to fixed fractions of $\epsilon$. A scalar with absolute moment of order $s\in(1,2]$ at most $M$ can have its mean estimated to accuracy $\epsilon$ at fixed confidence using
\begin{equation}\label{eq:scalar}
 O_s\big(1+M^{1/(s-1)}\epsilon^{-s/(s-1)}\big)
\end{equation}
samples. For $M>0$ discard values larger in magnitude than $T=(2M/\epsilon)^{1/(s-1)}$. The resulting bias is at most $MT^{1-s}$ and variance at most $MT^{2-s}$. Chebyshev's inequality suffices. For $D_0$ take $s=\min(q/2,2)$ and $M=2$. This costs $O_q(\epsilon^{-\tau}+\epsilon^{-2})$ labels.

\subsection{Choosing which pairs to retain}

For two independent labeled examples $Z=(X,e)$, $Z'=(X',e')$, the raw kernel $ee'B(X,X')$ has mean $Q$. Define $j(e)=0$ for $|e|\le1$ and $j(e)=j$ for $2^{j-1}<|e|\le2^j$, $j\ge1$. Retain the kernel only for pairs satisfying a joint bound on their two levels,
\[
 f(Z,Z')=ee' B(X,X')\ind\{j(e)+j(e')\le J\}.
\]
The sum of the levels permits a large residual to interact with a small one. We use an integer $J\ge0$ for which $2^J$ is within a factor two of a sufficiently large constant depending on $q$ times $\epsilon^{-2/(q-2)}$.

For the bias let $v^{(j)}_x=\sqrt{p_x}\E[e\ind\{j(e)=j\}\mid X=x]$ and put $\alpha=(q-2)/2$. Conditional Jensen gives
\begin{equation}\label{eq:bands}
 \sum_{j\ge0}2^{2\alpha j}\|v^{(j)}\|^2
 \le 1+2^{q-2}\E|e|^q\le C(q).
\end{equation}
Here and below $C(q)$ may change between uses. Put $b_j=2^{\alpha j}\|v^{(j)}\|$. For each integer $l$, Cauchy--Schwarz gives $\sum_{i+j=l}b_i b_j\le\sum_i b_i^2$. Since $\|K\|_{\op}\le1$,
\begin{equation}\label{eq:bias}
 |Q-\E f|\le\sum_{l>J}2^{-\alpha l}\sum_{i+j=l}b_i b_j
 \le C(q)2^{-\alpha J}.
\end{equation}
Choosing the constant in the cutoff ensures bias at most $\epsilon/4$.

\subsection{One shared observation}

Average $f$ over all unordered pairs of $n$ independent labeled observations. Writing $f_1(Z)=\E[f(Z,Z')\mid Z]$, the variance is bounded by
\begin{equation}\label{eq:var}
 \frac4n \E f_1^2+\frac{2}{n(n-1)}\E f^2 .
\end{equation}
Indeed disjoint pairs have zero covariance. A single shared index contributes $\operatorname{Var}(f_1)$ and a repeated pair contributes $\operatorname{Var}(f)$.

Put $u_j=\sum_{i\le j}v^{(i)}$ for $j\ge0$, zero otherwise. By Jensen $\|u_j\|\le1$ for all $j$. For a vector $u$ on the support write $g_u(x)=(Ku)_x/\sqrt{p_x}$. Then $f_1=e\,g_{u_{J-j(e)}}(X)$. Summing over levels gives
\[
 \E f_1^2\le\sum_{j=0}^J 2^{2j}\|K u_{J-j}\|^2\le C\,2^{2J}.
\]
For a second bound depending on $k$, it is important that the retained conditional mean varies with the observed response. Define an envelope
\[
 G(x)=\sum_{i\ge0}\big|g_{v^{(i)}}(x)\big|.
\]
By \eqref{eq:bands}, $\sum_i\|v^{(i)}\|\le C(q)$. The contraction and row bounds of Lemma~\ref{lem:kernel} imply
\[
 \E G(X)^2\le C(q),\qquad
 \|G\|_\infty\le C(q)\sqrt k.
\]
Indeed $|g_u(x)|\le\sqrt{K_{xx}/p_x}\|u\|$. H\"older's inequality now yields
\[
 \E f_1^2\le(\E|e|^q)^{2/q}
          (\E G^{2\tau})^{1/\tau}
 \le C(q)k^{2/q}.
\]
Combining the bounds shows that $O_q(A_q)$ labels control the first term of \eqref{eq:var} to order $\epsilon^2$.

\subsection{A repeated pair}

On retained pairs $|ee'|\le2^J$. Hence
\begin{equation}\label{eq:tracebound}
 \E f^2\le 2^{2J}\sum_{xz}K_{xz}^2\le h\,2^{2J}.
\end{equation}
For $2<q\le4$, put $m_x=\E[|e|^{q/2}\mid X=x]$. Bounding $|ee'|^{2-q/2}$ on the retained part gives
\begin{align}
 \E f^2
 &\le 2^{(2-q/2)J}\sum_{xz}K_{xz}^2 m_xm_z
 \le 2^{(2-q/2)J}\sum_x K_{xx}m_x^2
 \le k\,2^{(2-q/2)J} .\label{eq:lowq}
\end{align}
The last two steps use $2m_xm_z\le m_x^2+m_z^2$, the diagonal bound and $\sum_x p_x m_x^2\le2$.

For $q\ge4$ let $s_x=\E[e^2\mid X=x]$. Dropping the indicator only increases the second moment. Thus
\begin{align}
 \E f^2
 &\le\sum_{xz}K_{xz}^2s_xs_z
 \le\sum_x K_{xx}s_x^2 \nonumber\\
 &\le (\tr K)^{1-4/q}\left(\sum_x K_{xx}s_x^{q/2}\right)^{4/q}
 \le h^{1-4/q} k^{4/q} .\label{eq:highq}
\end{align}
For $q=4$ the middle inequality is interpreted directly without a trace factor. For the final bound use $\sum_xp_x s_x^{q/2}\le2$. Taking the better of \eqref{eq:tracebound} and the appropriate second bound shows that $O_q(C_q)$ labels suffice for the remaining term of \eqref{eq:var}. With sufficiently large constants, Chebyshev's inequality, \eqref{eq:bias} and the estimate of $D_0$ yield the passive upper bound in Theorem~\ref{th:pass}.

If $q=4$ and $s_x\le2$ everywhere, use the raw pair kernel. Its one-index second moment is at most $2\|Kv\|^2\le2$, and its pair second moment is at most $4h$. This proves the conditional upper bound in Theorem~\ref{th:four}.

\section{Choosing inputs before observing responses}\label{sec:choice}

Design information permits two different sampling distributions, one for each part of \eqref{eq:decomp}. For $D_0$ take $s=\min(q/2,2)$ and $\nu=s/(s-1)$. Draw input $x$ with probability
\[
 b_x=p_x a(x)^\nu/Z_a,\qquad Z_a=\sum_xp_x a(x)^\nu\le h/k .
\]
When $Z_a=0$ the target is zero. Otherwise sample a response and use the importance-weighted variable $p_x a(x)e^2/b_x$, whose expectation is $D_0$. Its $s$th absolute moment is bounded by $2Z_a^{s-1}$ since $\nu(s-1)=s$. Formula~\eqref{eq:scalar} costs $O_q(1+(h/k)\epsilon^{-\nu})$ labels.

For $Q$, let $t=\tr K$. If $t=0$, then $Q=0$. Otherwise take the mixture
\[
 b_x=\tfrac12(p_x+K_{xx}/t).
\]
Use iid inputs from $b$ followed by independent conditional responses. On two draws the raw importance-weighted kernel is
\[
 f_b(Z,Z')= e e'\frac{\sqrt{p_Xp_{X'}}K_{XX'}}{b_X b_{X'}}.
\]
Its mean is $Q$. Positive semidefiniteness yields $K_{xz}^2\le K_{xx}K_{zz}$. Thus
\begin{equation}\label{eq:choiceall}
 \E_b f_b^2\le
 \left(\sum_x p_x s_x K_{xx}/b_x\right)^2\le4t^2 ,
\end{equation}
where $s_x=\E[e^2\mid X=x]$ and $\E e^2=1$. At $d=1$ this is bounded by four for every $q>2$, proving the chosen upper bound in one dimension.

For $q\ge4$ use the repeated-pair estimate
\[
 \E_b f_b^2
 \le\sum_x K_{xx}(p_xs_x/b_x)^2\le t\sum_xp_xs_x^2\le2h ,
\]
where $b_x^2\ge p_x K_{xx}/t$. For one shared index write
\[
 J(x)=(p_x/b_x)\,g_v(x)^2.
\]
Since $g_v(x)^2\le K_{xx}/p_x$, we have $J(x)\le 2t$ and $\E_P J(X)\le2$. The squared first projection has expectation
\[
 \sum_xp_x s_x J(x)\le
  (\E |e|^q)^{2/q}(\E_P J^\tau)^{1/\tau}
 \le C(q)h^{2/q}.
\]
Inserting into \eqref{eq:var} gives $O_q(h^{2/q}\epsilon^{-2}+\sqrt h/\epsilon)$ labels for $q\ge4$. The appendix adds the accuracy cap and treats lower moments. These choices use only input probabilities and known leverages. Unrestricted conditional draws can also be simulated from an iid input stream by waiting for a desired input before requesting its label. This can require a very large number of unlabeled observations.

\section{A rare contribution to the diagonal}\label{sec:diag}

We next prove the matching lower bounds. In all constructions we describe a variable $e$ with $\E e^2=1$ and $\E Xe=0$. We then take $Y=e/M$, with $M\ge1$ a common upper bound on $|e|$ across the alternatives. This makes $\beta_*=0$ optimal, $L=M^{-2}$ and $e$ exactly the normalized residual. All input and response marginals, and all second moments, will be fixed within each test. The inputs have norm at most one. The constructions do not rely on hiding the normalization constant.

For two hypotheses whose $R_k$ values differ by more than $2\epsilon$, a uniformly successful estimator gives a test requiring transcript total variation at least $1/3$. We will also use mixtures when every component on one side has the same target. Free side information is identical under the hypotheses.

Set $u=(8\epsilon)^\tau$, $w=h/(4k)$. First suppose $u\le w$. With probability $w$, draw $X$ uniformly from $h$ standard basis directions, and otherwise use zero. Conditional on $X$, the residual is a fair random sign times one of two magnitudes
\[
 b=u^{-1/q},\qquad a=\sqrt{(1-u^{1/\tau})/(1-u)}\le1.
\]
In both experiments the high magnitude $b$ has total probability $u$. In the first it occurs only on zero inputs, with conditional probability $u/(1-w)$. In the second it occurs only on nonzero inputs, with conditional probability $u/w$ at each. The other responses have magnitude $a$. This gives $\E e^2=1$, $\E|e|^q\le2$, and conditional mean zero. Therefore the quadratic term vanishes. The expected leverage of a zero row is zero and that of a nonzero row is at least $1-(k-1)/(4k)\ge3/4$, by the event that no other copy occurs. The gap between the two $R_k$ values is at least
\[
 \tfrac34 u(b^2-a^2)\ge \tfrac34(8\epsilon-u)>2\epsilon
\]
for sufficiently small $\epsilon$ depending on $q$.

A passive pair has total variation distance at most $2u$ between the alternatives. At any specified input the conditional distance is at most $u/w$. Coupling replies as long as earlier transcripts agree gives lower bounds $\Omega_q(\epsilon^{-\tau})$ passive and $\Omega_q((h/k)\epsilon^{-\tau})$ chosen, including adaptive strategies, whenever $u\le w$. If $u>w$, the claimed chosen lower bound from this term is bounded by a constant depending on $q$. For the passive claim in this remaining regime it suffices to use the construction of the next section. Indeed $u>w$ implies $k> (4u)^{-1}$, hence $A_q\gtrsim_q\epsilon^{-\tau}$.

\section{A single input dimension can be difficult}\label{sec:rare}

This section proves the passive lower bound of order $A_q$. Most inputs share a small magnitude. A rarer input has larger magnitude and a large normalized label, so its interaction with typical rows is amplified. A third input makes the population coefficient exactly zero while remaining unlikely to appear in the fitted batch.

Fix $c=2^{-4\tau}$ and set
\[
 p=\max\{c/k,(64\epsilon/c)^{2\tau}\},\qquad
 z=c/(100k),\qquad u=1-p-z,\qquad b=z/10 .
\]
For sufficiently small $\epsilon$ we have $p\le c$, $p^{1/\tau}\le1/16$, $u\ge.9$. Use a fair independent orientation $\eta\in\{-1,1\}$ and put $X=\eta x$ in one coordinate, padding with zeros as necessary. Let $e=\eta a_x\sigma$ where $\sigma$ is a sign independent of $\eta$ given the row type. The three types have the following probabilities, magnitudes and conditional sign means for a parameter $s\in[0,1/2]$.
\[
\renewcommand{\arraystretch}{1.35}\begin{array}{lcccc}\toprule
 \text{type}&\text{probability}&x&a_x&\E[\sigma\mid\text{type}]\\ \midrule
 \text{ordinary}&u&b&a=\sqrt{(1-z-p^{1/\tau})/u}&1/2\\
 \text{rare}&p&b/\sqrt p&p^{-1/q}&s\\
 \text{anchor}&z&1&1&-\big(ua/2+p^{1/(2\tau)}s\big)/10\\ \bottomrule
\end{array}
\]
All input magnitudes are distinct and at most one. The ordinary amplitude belongs to $[.8,1]$. The last sign mean ensures $\E Xe=0$ and has absolute value at most $.2$. By construction $\E e^2=1$ and $\E |e|^q\le u+1+z\le2$. The random orientation fixes the response marginal independently of $s$. Each conditional second moment is fixed, so only the quadratic term in \eqref{eq:decomp} varies.

Write $\mu_x(s)=a_x\E[\sigma\mid x]$. In the scalar design the gain from distinct positions is
\[
 Q(s)=(k-1)\E\left[
   \frac{x_1 x_2}{\sum_{i=1}^k x_i^2}\,\mu_{x_1}(s)\mu_{x_2}(s)\right].
\]
The orientation factors cancel. We claim
\begin{equation}\label{eq:amplify}
 Q(s)-Q(0)\ge (c/8)p^{1/(2\tau)}s.
\end{equation}

First consider one ordinary and one rare row. With probability at least $.99$ the remaining $k-2$ positions contain no anchor. Conditional on that event their squared magnitudes in units of $b^2$ have mean $(u+1)/(1-z)\le3$. Jensen's inequality for the reciprocal gives
\[
 \E\left[\frac{x_1x_2}{\sum_i x_i^2}
    \ \middle|\ \text{ordinary, rare}\right]
 \ge\frac{.99}{\sqrt p(1+1/p+3(k-2))}
 \ge\frac{.99c}{2k\sqrt p}.
\]
Here $p\ge c/k$ and $c\le1/16$. Including both orders, multiplying by $(k-1)up\,a p^{-1/q}s$, and using $(k-1)/k\ge1/2$, this contributes at least $.17c\,p^{1/(2\tau)}s$ to the difference.

Ordinary--ordinary terms are unchanged. Rare--rare and anchor--anchor differences are nonnegative. For an anchor paired with another row the geometric coefficient is bounded by the other magnitude. The absolute changes from mixed anchor pairs are therefore bounded by
\[
 2kz\left[
  \frac{ua b}{20}p^{1/(2\tau)}s
  +.2p\,p^{-1/q}\frac b{\sqrt p}s
 \right]\le .005c\,p^{1/(2\tau)}s .
\]
This proves \eqref{eq:amplify}.

Now compare $s=0$ with $s=(32\epsilon/c)p^{-1/(2\tau)}\le1/2$. The separation is at least $4\epsilon$. For signs whose means are in $[-1/2,1/2]$, relative entropy between the two laws is at most twice the squared difference of means, by the chi-squared upper bound. The divergence per passive observation is at most
\[
 2p s^2+2z p^{1/\tau}s^2/100\le 3p s^2.
\]
By independence and Pinsker's inequality, a successful estimator requires
\[
 n\gtrsim_q (p s^2)^{-1}
 \asymp_q \epsilon^{-2}p^{-2/q}
 \asymp_q \min\{ k^{2/q}\epsilon^{-2},\epsilon^{-2\tau}\}.
\]
The anchor is essential to this particular comparison. Its effect on the population normal equations is first order even though it rarely enters the empirical interaction. Both hypotheses have the same optimal population map.

\section{Many coordinates and repeated observations}\label{sec:axes}

The second mechanism hides a squared norm in the conditional labels. Its cost comes from seeing more than one weakly informative sign on the same axis. The construction uses only two positive scales on each active axis.

\begin{lemma}[A sign family]\label{lem:family}
Suppose $0<p\le1$, $1\le m\le\min(d,kp)$, and let $u\in[-1/2,1/2]^m$. There are laws in $\mathcal P_q$ with fixed marginals and second moments for which
\begin{equation}\label{eq:family}
 1-R_k=D_*+\gamma\,\frac{\|u\|^2}{m},\qquad
 \gamma\ge p^{1/\tau}/8 ,
\end{equation}
where $D_*$ and $\gamma$ are independent of $u$. A sample identifies an active coordinate with probability $p$, in which case the information about $u$ is one independent sign with mean $u_j$ on a uniformly chosen coordinate $j$. The inactive sample has no information. If $p=1$, all residuals have magnitude one.
\end{lemma}

\begin{proof}
With probability $1-p$ set $X=0$. Choose the residual sign uniformly and give it magnitude $\sqrt{(1-p^{1/\tau})/(1-p)}\le1$. Omit this component for $p=1$. Otherwise choose a uniform axis $j$ among $m$, a fair sign $\eta$, and an independent scale
\[
 a=\begin{cases}
 \beta/(1-\beta),&\text{with probability }1-\beta,\\
 1,&\text{with probability }\beta,
 \end{cases}
 \qquad \beta=1/(100k).
\]
Set $X=\eta a\,e_j$, where $e_j$ here denotes the $j$th coordinate vector. Let $\xi=1$ on the smaller scale and $\xi=-1$ on the larger one. Use residual $e=p^{-1/q}\eta\xi\sigma$ for a fresh sign $\sigma$ of mean $u_j$. The orientation preserves the response marginal and $\E a\xi=0$ gives the normal equations. The variance is one and the $q$th absolute moment is at most two. The diagonal term in \eqref{eq:decomp} is fixed.

Distinct axes do not interact. Given two positions on the same active axis, let $T$ be the sum of squared magnitudes of the remaining rows on it. The contribution coefficient in \eqref{eq:family} is
\[
 \gamma=(k-1)\frac{p^2}{m}\,p^{-2/q}
 \E\left[\frac{\xi_1\xi_2a_1a_2}{a_1^2+a_2^2+T}\right].
\]
Preassign the large-scale marks independently to every position, including inactive ones. With probability at least $.99$ no mark occurs in the batch. On that event the ratio is $1/(2+N)$ for $N$ binomial with parameters $k-2,p/m$. A negative term requires a large mark on one of the first two positions and has absolute value at most $1/2$. Jensen gives a lower bound on the expectation of
\[
 \frac{.99}{2+kp/m}-\beta\ge \frac{m}{4kp},
\]
since $1\le kp/m\le k$. Substitution proves the lemma.
\end{proof}

\subsection{A label floor for both experiments}

Take $m=p=1$ and compare $u_1=1/4$ with $u_1=1/4+64\epsilon$. Both are in range for small $\epsilon$ and \eqref{eq:family} gives separation at least $4\epsilon$. Each label at any input has relative entropy $O(\epsilon^2)$ between the alternatives. The chain rule bounds the divergence under arbitrary adaptive input choices by $O(n\epsilon^2)$. Thus both experiments require $\Omega(\epsilon^{-2})$ observations. Combined with Sections~\ref{sec:diag} and \ref{sec:choice}, this proves the one-dimensional claim in Theorem~\ref{th:active}.

\subsection{Testing an unknown sign pattern}

Under the null take $u=0$. Under the alternative draw $u_j=\delta\omega_j$ independently with $\omega_j$ fair signs, once for the entire law. If $\delta\le1/2$ and $p^{1/\tau}\delta^2/8>2\epsilon$ the two targets are separated. Let $\mathcal L$ be the likelihood ratio of the mixture of $n$-observation alternatives to the null. For two independent sign patterns the one-observation product of likelihood ratios has expectation $1+(p\delta^2/m)\sum_j\omega_j\omega_j'$. It follows that
\[
 \E_0\mathcal L^2
 =\E_{\omega,\omega'}\left(1+\frac{p\delta^2}{m}
       \sum_j\omega_j\omega_j'\right)^n
 \le\cosh(np\delta^2/m)^m
 \le\exp\left(\frac{n^2p^2\delta^4}{2m}\right).
\]
Since total variation is at most $\sqrt{\E_0\mathcal L^2-1}/2$, the passive sample count must obey
\begin{equation}\label{eq:pairlower}
 n\gtrsim \sqrt m/(p\delta^2).
\end{equation}
Taking $p=1$, $m=h$ and $\delta^2=24\epsilon$ proves the remaining lower bound for the conditional class in Theorem~\ref{th:four}.

\subsection{Choosing the active mass}

Put $p_0=(128\epsilon)^\tau$ and choose $\epsilon$ small enough that $p_0<1$. For any $p\in[p_0,1]$ use $\delta^2=24\epsilon p^{-1/\tau}\le 1/4$. This ensures separation at least $3\epsilon$. The lower bound \eqref{eq:pairlower} becomes
\[
 n\gtrsim \sqrt m\, p^{-2/q}/\epsilon.
\]
If $q\ge4$, take $m=h$ and $p=\max(p_0,h/k)$. These choices are admissible, and give the claimed $C_q$ up to constants depending only on $q$.

For $2<q<4$ take $p=p_0$. If $kp_0\ge1$, let $m=\min(h,\lfloor kp_0\rfloor)$. This is at least half of $\min(h,kp_0)$ and yields
$n\gtrsim_q\min\{\sqrt h\,\epsilon^{-\tau},\sqrt k\,\epsilon^{-\tau/2}\}$. If $kp_0<1$, the latter minimum is $O_q(\epsilon^{-\tau})$, already covered by Sections~\ref{sec:diag} and \ref{sec:rare}.

These separate lower bounds combine by taking their maximum, which is equivalent up to a constant factor to their sum. This proves Theorem~\ref{th:pass}. Its specialization at $q=4$, the conditional estimates and the one-dimensional chosen result give Theorem~\ref{th:four}.

\section{Computation, ridge and prediction}\label{s:practical}

\subsection{Passive computation without a probability table}

\begin{proposition}[Unlabeled backgrounds]\label{th:mc}
Given the population predictor and residual scale, use the labeled sample sizes in Section~\ref{sec:passive} with enlarged constants. Write $n\ge2$ for the pair sample and $n_D$ for the diagonal sample. Put $P_n=\binom n2$ and $M=\max\{1,\lceil C(k-1)^2/(P_n\epsilon^2)\rceil\}$. The original label orders and constant confidence hold using $n_D(k-1)+P_nM(k-2)$ fresh iid unlabeled inputs.
\end{proposition}
\begin{proof}
For each diagonal observation replace $a(X)$ by $H_{11}$ using one independent background of $k-1$ inputs. Its product with $e^2$ has the same mean and moment envelope since $0\le H_{11}\le1$. Truncate this variable as in \eqref{eq:scalar}. For each unordered labeled pair replace $B$ by $(k-1)$ times the average of $H_{12}$ on inserting that pair before $M$ independent backgrounds of length $k-2$. The conditional expectation given the labeled rows equals the product-truncated statistic. Every off-diagonal entry of a positive contraction belongs to $[-1/2,1/2]$, by comparing quadratic forms on the normalized sum and difference of two coordinate vectors. Using independent backgrounds across pairs, the extra variance is bounded by
\[
 \frac{(k-1)^2}{4MP_n^2}\sum_{i<j}
 \E[e_i^2 e_j^2\ind\{j(e_i)+j(e_j)\le J\}]
 \le\frac{(k-1)^2}{4MP_n}.
\]
The last step uses independence and the normalized second moment. Omit the indicator for the raw conditional-moment estimator. Total variance and Chebyshev give the result.
\end{proof}

This is a sufficient unlabeled budget. Column elimination and orthonormalization take $O((n_D+P_nM)kd^2)$ real operations, allowing singular designs. This differs from subsampling pairs in an incomplete $U$-statistic~\cite{incomplete}. Section~\ref{s:pool} also treats finite pools that supply the inputs to be labeled.

\subsection{Sampling inputs jointly}

For $Z_K=\sum_{xz}\sqrt{p_xp_z}|K_{xz}|>0$, sample $(x,z)$ with probability $\sqrt{p_xp_z}|K_{xz}|/Z_K$ and report $Z_K\sign(K_{xz})ee'$ using two independent conditional labels even at $x=z$. This is unbiased for $Q$. Under $s_x\le S$ its second moment is at most $S^2Z_K^2$. In the sign family of Lemma~\ref{lem:family}, within each axis the cross entry has the sign of the product of the two orientations. Conjugating by those signs gives the entrywise absolute matrix and preserves its operator norm. Distinct axes do not interact. Thus $Z_K\le1$ by testing this contraction on $(\sqrt{p_x})_x$. Sampling pairs removes the need to wait for a collision there. In general Cauchy--Schwarz gives only $Z_K\le\sqrt h$. The fixed-list lower bound in the appendix allows arbitrary joint lists.

\subsection{Centered ridge on a feature space}

Let $D$ have rows in a real Hilbert space with finite input support. All calculations reduce to the support span and can use Gram matrices, including in an infinite-dimensional reproducing kernel Hilbert space. For $\lambda\ge0$ define
\[
 R_{k,\lambda}^{\rm pen}
 =\E\min_u k^{-1}\{\|\mathbf e-Du\|^2+\lambda\|u\|^2\},
 \qquad H_\lambda=D(D^\T D+\lambda I)^{-1}D^\T,
\]
using the pseudoinverse at zero. The penalty is on the change from the population fit in normalized units. The minimum is $\mathbf e^\T(I-H_\lambda)\mathbf e/k$. Lemma~\ref{lem:kernel} holds with the regularized matrices and $h_\lambda=\max(1,\E\tr H_\lambda)$ replacing $h$. The proof already uses positive $\lambda$. Its bound on $\tr K$ uses the expected regularized leverage sum for $k-1$ rows, at most that for $k$ since $S\mapsto I-\lambda(S+\lambda I)^{-1}$ is increasing in positive semidefinite order. Use rank monotonicity at zero.

Thus the passive, fixed and adaptive \emph{upper} bounds transfer with $h_\lambda$ or any known upper bound in $[1,k]$. The floor at one preserves the baseline terms. Matching lower bounds need extra hypotheses. For example, $\|X\|\le1$ gives $\|H_\lambda\|_{\op}\le k/\lambda$, so at $\lambda\ge k/\epsilon$ the constant one suffices. Ordinary ridge centered at zero and training error excluding the penalty are different targets.

\smallhead{A matching class with an effective-dimension cap.}
Fix any finite penalty $\lambda\ge0$ and a known budget $1\le r\le k$, and range over finite-support designs in a Hilbert space of dimension at least $\lfloor r\rfloor$ with $\E\tr H_\lambda\le r$. Allow arbitrary feature lengths. The two-sided passive, fixed and adaptive comparisons of Theorems~\ref{th:four}--\ref{th:active} hold with $h=r$ for the penalized fraction, retaining the same adaptive logarithmic gap. For the specific one-dimensional conclusions use a one-dimensional space. The upper proof uses only the cap. For the lower proof take the existing hard families in dimension $\lfloor r\rfloor$ and multiply every input by the same $u>0$. Their rank and thus their regularized effective dimension are at most $\lfloor r\rfloor$. Scaling preserves the population residual, the equality of disclosures within each family and the information in any label. The regularized hat matrix on each original design now uses penalty $\lambda/u^2$. Its limit is the unregularized projector as $u\to\infty$. There are only finitely many possible input batches within each fixed comparison, so choose one finite $u$ giving operator norm error at most $\epsilon$ on every batch. Since $\E\|\mathbf e\|^2=k$, a successful penalized estimator would estimate the original target within $2\epsilon$. Apply the lower comparisons at $2\epsilon$, which changes costs by only fixed factors. This scaling argument requires the ability to enlarge features and does not cover a prescribed bounded kernel.

\subsection{Test error and optimism under a stability condition}

Put $\Sigma=\E XX^\T$ and $A=(D^\T D+\lambda I)^{-1}D^\T$ with the same inverse convention. Use $\widehat\beta=\beta_*+\sqrt L A\mathbf e$, the fit closest to $\beta_*$ at zero penalty. Set
\[
 W=kA^\T\Sigma A,\qquad J_\lambda=2H_\lambda-H_\lambda^2.
\]
The normalized independent test loss and optimism are
\[
 R^{\rm test}=1+\E[\mathbf e^\T W\mathbf e/k],\qquad
 R^{\rm test}-R^{\rm train}=\E[\mathbf e^\T(W+J_\lambda)\mathbf e/k].
\]
Expand on a fresh row and use $\E Xe=0$ for the first identity. For the second the training residual is $(I-H_\lambda)\mathbf e$ and training loss excludes the penalty. The $k$ in $W$ offsets the normalization of the quadratic form. At zero penalty the usual minimum-norm fit differs by $-(I-AD)\beta_*$ on singular designs. The companion~\cite{companion} develops the general identities.

\begin{corollary}[Stable prediction]\label{th:stable}
If $W\preceq \rho H_\lambda$ on every possible batch for a known constant $\rho$, the passive, fixed and adaptive upper rates apply to both displayed targets, with $h_\lambda$ and constants depending also on $\rho$. A sufficient condition at $\lambda>0$ is $k\|\Sigma\|_{\op}\le\rho\lambda$.
\end{corollary}

\begin{proof}
For $T=W$ or $W+J_\lambda$, let $c=\rho+2$. Then $0\preceq T\preceq cH_\lambda$ since $0\preceq H_\lambda\preceq I$. The sufficient condition gives the comparison by congruence. Use the definitions of $a,K$ with $T/c$ in place of $H$. Conditional independence gives the diagonal plus $v^\T K v$. This cross kernel can be indefinite. Nevertheless $\diag(a)+K$ and $\diag(a)$ both lie between zero and $I$, hence $\|K\|_{\op}\le1$.

Let $\ell(x)$ be expected regularized leverage with the specified row and $k-2$ background rows. Set $u_x=(k-1)p_x\ell(x)$. Then $\sum u_x\le h_\lambda$ and $u_x\le k p_x$. Appending a row cannot increase the leverage of the specified row, by inverse monotonicity and a limit at zero. Positivity of $T$, conditioning and Cauchy--Schwarz give $|K_{xz}|\le\sqrt{u_xu_z}$. Exchangeability and $(T/c)^2\preceq T/c$ give
\[
 \sum_z K_{xz}^2
 \le (k-1)^2p_x\E[(T/c)_{12}^2\mid X_1=x]
 \le (k-1)p_x a(x)\le u_x .
\]
Thus the passive projection and repeated-pair estimates hold with $u_x$ as row bound, changing only constants. For chosen labels tilt by $b_x=(p_x+u_x/\sum_z u_z)/2$, omitting the pair if the sum vanishes. Under this tilt the operator norm, absolute entry bound, row squared sum and total squared sum in the appendix hold with $h_\lambda$. In particular $\sum_z b_z C(x,z)^2\le u_x/b_x\le 2h_\lambda$, replacing the comparison to $C(x,x)$ in \eqref{e:row} and \eqref{e:repeat}. No later known-design upper-bound step needs positivity. Rescale by $c$.
\end{proof}

Without stability even bounded signs and isotropic populations can have unbounded worst-case test-error costs~\cite{companion}. The identities alone do not imply matching lower bounds for optimism.

\section{Finite checks}\label{sec:checks}

The accompanying \emph{check.py} uses deterministic enumeration in double precision. Its purpose is to test the reduction, the variance calculation and the size of the effects in the lower bounds. These checks are separate from the proofs.

\smallhead{Fitting versus the interaction formula.}
Take five inputs $(0,0),(1,0),(0,1),(.6,.8),(.02,.3)$ with probabilities $(.1,.2,.3,.39,.01)$. Give the residual conditional magnitudes proportional to $(.5,.8,.9,1,2.3)$, normalized to second moment one. Its conditional sign means at the first, fourth and fifth inputs are $0,.6,-.8$. Solve the two normal equations for the remaining means, obtaining $-.8752$ and $-.672888\ldots$. The fourth moment is approximately $1.357$. This example includes both singular designs and nonparallel nonorthogonal rows.

For $k=2,3,4,5$, solving every labeled batch by least squares and summing with multinomial weights gives $R_k$ equal to $.115281,.300239,.445713,.550389$, respectively, rounded to six decimal places. Computing the kernel separately on ordered unlabeled designs and applying \eqref{eq:decomp} matches to within $10^{-12}$. For each design size and $J=0,\ldots,4$, we also enumerate the complete sampling law of the pair estimator for $n=3,4$, with and without the importance weights from Section~\ref{sec:choice}. Direct variances agree within $10^{-12}$ with the projection formula
\[
 \operatorname{Var}(U)=
 \frac{4(n-2)}{n(n-1)}\operatorname{Var}(f_1)+\frac2{n(n-1)}\operatorname{Var}(f).
\]
The absolute bias need not decrease with each increment of $J$. At $k=5$ it goes from $.00390$ to $.07978$ to $.00250$ at the first three cutoffs, due to cancellation of signed interactions. Bound~\eqref{eq:bias} controls an envelope.

\smallhead{One-dimensional lower-bound mechanism.}
For a test at visible scales, take the three types of Section~\ref{sec:rare} with $q=4$, $p=1/k$, $z=1/(100k)$, $b=z/10$, and compare $s=0$ with $s=1/4$. These constants serve the illustration. The proof uses a smaller minimum rare mass and a gap tuned to the desired accuracy. Table~\ref{tab:rare} uses the absolute gap in $R_k$ and relative entropy from $s=0$ to $1/4$. We sum the two counts of rare and anchor rows among positions $3,\ldots,k$. The omitted probability when either count exceeds 40 is below $10^{-46}$ by a binomial tail bound.

\begin{table}[ht]
\centering
\caption{One-dimensional example. The two entropy columns give $k$ times the divergence per passive label and the largest divergence at a single chosen input.}\label{tab:rare}
\begin{tabular}{rrrrr}
\toprule
$k$ & $|\Delta R_k|$ & $k^{1/4}|\Delta R_k|$ & $k\,\kl_{\rm pass}$ & $\max_x\kl_x$\\
\midrule
16   & .042500 & .084999 & .032270 & .032269\\
64   & .031973 & .090433 & .032270 & .032269\\
256  & .023029 & .092117 & .032269 & .032269\\
1024 & .016348 & .092477 & .032269 & .032269\\
4096 & .011547 & .092376 & .032269 & .032269\\
\bottomrule
\end{tabular}
\end{table}

\smallhead{Many axes.}
For Lemma~\ref{lem:family} we sum the binomial number of background rows on the specified axis, then the conditional number of large marks among those rows. We use $q\in\{3,4,6\}$, $k\in\{2,8,32,128,512\}$ and $p\in\{1,1/2,1/8,1/64\}$ with $kp\ge1$. We take each distinct $m$ among $1,\max(1,\lfloor kp/4\rfloor),\lfloor kp\rfloor$. Across the 120 cases, $\gamma/p^{1/\tau}$ ranged from $.24749$ to $.99112$ to the indicated precision, above the analytic lower bound $1/8$.

\smallhead{Unlabeled backgrounds and prediction.}
The script \emph{pools.py} enumerates twelve settings on a four-point design in dimension two, with $k=2,3,4,5$ and penalties $0,1/8,2$. It compares direct conditional sign enumeration against the diagonal and pair formulas for penalized gain, test excess and unpenalized training gain. The maximum discrepancy was below $1.3\cdot10^{-15}$. The residual-weighted conditional variance of $H_{12}$ stayed below $.0048$. Three six-index pools check the identity for the empirical target, the fixed-background matrix inequalities and guarded pilot densities, including a zero pilot. These tests do not identify optimal pool sizes.

\section{Scope and open questions}

The two label experiments have exactly the same disclosed information. The gap between their one-dimensional costs therefore describes the value of choosing the input at which to observe the next response. Both the conditional variance and the conditional mean can vary substantially with the input. If the conditional mean were known to be linear, the interaction of the population residuals at distinct positions would vanish and the mechanisms in Sections~\ref{sec:rare} and~\ref{sec:axes} would disappear.

The unlabeled budgets in Proposition~\ref{th:mc} and Section~\ref{s:pool} are sufficient. Their optimal order and the cost of learning a poorly conditioned population predictor or a small residual scale are unresolved. For the adaptive logarithm in \eqref{e:adapt}, a subsequent manuscript~\cite{adapt} reports a matching rate for $q\ge4$ when $\epsilon\sqrt h\ge\epsilon^{-(2\tau+\delta)}$ for fixed $\delta>0$. This leaves the unrestricted comparison open.

\appendix
\section{Chosen designs after a change of measure}
\label{s:change}
We give the higher-dimensional arguments from~\cite{chosen}, with notation local to the appendix. The diagonal is already treated in Section~\ref{sec:choice}. We use the same $a,K,Q$, writing $a_x=a(x)$. Recall that $D=(h/k)\ee^{-\tau}$ and $\lambda=q/[2(q-1)]$ in the rate formulas. Here $\lambda$ is unrelated to ridge. Write $\mathcal X$ for the input support. For the lower bounds the dense pairing is the Forrelation statistic~\cite{aa,bggs}. We state and prove the Gaussian comparison of~\cite{amidi}.

\smallhead{Changing the reference distribution.}
If $t=0$ then $Q=0$. Otherwise combine the proposal of Section~\ref{sec:choice} with the change of variables
\begin{equation}\label{e:tilt}
 b_x=\tfrac12(p_x+K_{xx}/t),\qquad
 Z=\sqrt{p_X/b_X}\,e,\qquad C(x,z)=K_{xz}/\sqrt{b_x b_z}.
\end{equation}
Hereafter $\E_b$ draws an input according to $b$ and then its original conditional label. The integral operator $C$ on $L^2(b)$ is a positive contraction by the isometry $u\mapsto(\sqrt{b_x}u(x))_x$. Its trace is $t$. We have
\begin{align}
 \E_b Z^2&=1,\qquad \E_b|Z|^q\le 2^{q/2},\qquad
 Q=\E_b[ZZ'C(X,X')],\label{e:new}\\
 |C(x,z)|&\le2h,\qquad
 \sum_z b_z C(x,z)^2\le C(x,x)\le2h,\qquad
 \sum_{xz} b_xb_z C(x,z)^2\le h.\label{e:row}
\end{align}
Primes denote independent copies. These follow from $p_x/b_x\le2$, $K^2\preceq K$ and positivity. Write $s_x=\E[Z^2\mid x]$, $g(x)=\E_b[C(x,X)Z]$. Then $\|g\|_{L^2(b)}\le1$. Any density $w$ with $\sum b_xw(x)=1$ may be used to choose the input. The label still determines $Z$ via \eqref{e:tilt}, even when the input is drawn from $bw$.

\section{One batch of chosen inputs}\label{s:fixed}

Here and in later bounds, $\lesssim_q$ allows a constant depending only on $q$. Accuracy and failure probabilities for component estimates can be reduced by fixed factors. The average $U$ of a symmetric function $f(A_i,A_j)$ over unordered pairs among $n\ge2$ iid observations satisfies
\begin{equation}\label{e:var}
 \Va(U)\le \frac4n\E f_1(A)^2+\frac{2}{n(n-1)}\E f(A,A')^2,\qquad
 f_1(A)=\E[f(A,A')\mid A].
\end{equation}
It follows by counting intersections of pairs, since disjoint pairs have zero covariance and pairs sharing one index have covariance $\Va(f_1)$.

Let $j(Z)=0$ for $|Z|\le1$, and $j(Z)=i$ for $2^{i-1}<|Z|\le2^i$, $i\ge1$. Write $U_i=2^i$ and $\alpha=(q-2)/2$. Take an integer $J$ with $2^J$ within a factor two of a sufficiently large constant times $\ee^{-1/\alpha}$. Under independent inputs from $b$, use
\[
 f=ZZ'C(X,X')\one\{j(Z)+j(Z')\le J\}.
\]
For $m_i(x)=\E[Z\one\{j(Z)=i\}\mid x]$ let $g_i=Cm_i$. In this section all function norms are with respect to $b$. Conditional Jensen gives
\begin{equation}\label{e:bands}
 \sum_i U_i^{2\alpha}\|m_i\|_2^2\lesssim_q1 .
\end{equation}
The bias is at most $\sum_{i+j>J}\|m_i\|_2\|m_j\|_2\lesssim_q 2^{-\alpha J}$, by Cauchy--Schwarz on each fixed sum of indices using \eqref{e:bands}. This is the product cutoff from Section~\ref{sec:passive} applied after \eqref{e:tilt}.

For the first projection, let $G=\sum_i |g_i|$. Then $\|G\|_2\lesssim_q1$ and $\|G\|_\infty\lesssim_q\sqrt h$ by \eqref{e:row} and $\sum_i\|m_i\|_2\lesssim_q1$. Consequently
\[
 \E_b f_1^2\le\E_b[Z^2 G^2]\lesssim_q
 (\E_b G^{2\tau})^{1/\tau}\lesssim_q h^{2/q}.
\]
Also $|f_1|\le 2^J G$, so $\E_b f_1^2\lesssim_q 2^{2J}$. The smaller bound divided by $\ee^2$ yields the first minimum in \eqref{e:fixed}.

For the repeated pair put $s=\min(2,q/2)$ and $a(x)=\E[|Z|^s\mid x]$. Since $|ZZ'|\le 2^J$ on retained pairs,
\begin{align}
 \E_b f^2
 &\le 2^{(2-s)J}\sum_{xz} b_x b_z C(x,z)^2 a(x)a(z)\nonumber\\
 &\le 2^{(2-s)J}\sum_x b_x C(x,x)a(x)^2
 \lesssim_q h\, 2^{(2-s)J}.\label{e:repeat}
\end{align}
We used $2ab\le a^2+b^2$ and $2s\le q$. There is a second bound that becomes essential in small dimension. By \eqref{e:row} and independence,
\[
 \E_b f^2\le 4h^2\,\E_b Z^2\,\E_b (Z')^2=4h^2.
\]
Taking the square root of the smaller of this bound and \eqref{e:repeat}, then dividing by $\ee$, gives the last minimum in \eqref{e:fixed}. This proves the fixed upper bound. Under the conditional bound of Theorem~\ref{th:four}, $s_x\le4$ after tilting. The raw pair has first and second terms bounded in second moment by $4$ and $16h$, respectively.

\begin{remark}[Why the dimension cap matters]\label{rm:cap}
Consider $q=5/2$, $\tau=5$, $d=h=1$ and $k=\lceil\ee^{-5}\rceil$, so $D\le1$. Retaining only the $\sqrt h\,\ee^{-\max(1,\tau/2)}$ branch in the last term of \eqref{e:fixed} would predict a necessary cost of order $\ee^{-5/2}$. In fact $|C|\le2$ and the raw pair has second moment at most four. Averaging $O(\ee^{-2})$ independent pairs therefore suffices for $Q$, and the diagonal needs only a bounded number of labels. Both designs can be fixed before observing any labels. The universal lower bound in Section~\ref{s:simple} gives the matching $\Omega(\ee^{-2})$. The same issue occurs for every $2<q<8/3$ by taking $k=\lceil\ee^{-\tau}\rceil$, since then $\tau/2>2$.
\end{remark}

\section{Using labels to choose a second design}\label{s:pilot}

The difficulty in \eqref{e:var} can come from a large value of $g$ where conditional responses are themselves large. A random batch can locate influential rows well enough to control this cost, even if the estimated $g$ has poor overall accuracy. We first isolate a general device that will also be used for heavier tails.

\begin{lemma}[Sampling from an estimated direction]\label{lem:gradient}
Let $w\ge1/2$ be a density relative to $b$. Define
\[
 M(w)=\sum_{xz} b_x b_z C(x,z)^2\frac{s_xs_z}{w(x)w(z)} .
\]
Given $w$, two batches of $n\ge2$ labels each give an unbiased estimator of $Q$ with mean squared error at most
\[
 C_0\left(\frac1n+\frac{h+M(w)}{n^2}\right)
\]
for an absolute constant $C_0$. The procedure requires no knowledge of $s_x$.
\end{lemma}
\begin{proof}
Use $n$ inputs from $bw$ to form
\[
 \widehat g(x)=\frac1n\sum_{i=1}^n C(x,X_i)Z_i/w(X_i),\qquad
 T=\sum_x b_x\widehat g(x)^2.
\]
The estimate is unbiased pointwise. By independence and \eqref{e:row},
\begin{align}
 \E T&\le1+4h/n,\label{e:energy}\\
 \E\sum_x b_x\frac{s_x}{w(x)}(\widehat g(x)-g(x))^2
 &\le M(w)/n.\label{e:weighted}
\end{align}
Choose the next $n$ inputs independently with density
$w'=\tfrac12(w+\widehat g^2/T)$ relative to $b$, taking $w'=w$ if $T=0$. On this new batch use the raw pair with importance weights
\[
 f=\frac{ZZ'C(X,X')}{w'(X)w'(X')}.
\]
Conditional on the pilot its expectation is $Q$ and its second moment is at most $4M(w)$. Its first projection is $Zg(X)/w'(X)$, whose conditional second moment satisfies
\[
 \sum_x b_x\frac{s_x g(x)^2}{w'(x)}
 \le 4T+4\sum_x b_x\frac{s_x}{w(x)}(g(x)-\widehat g(x))^2 .
\]
Use $g^2\le2\widehat g^2+2(g-\widehat g)^2$ and $\sum b_xs_x=1$. Average \eqref{e:var} using \eqref{e:energy}--\eqref{e:weighted}. The conditional expectation being constant, there is no additional variance term.
\end{proof}

For $q\ge4$ take $w=1$. Inequality \eqref{e:repeat} for the raw pair gives $M(1)\lesssim_q h$. The upper bound in \eqref{e:adapt} follows for this regime. The first and second batches each require $O_q(\ee^{-2}+\sqrt h/\ee)$ labels. They suffice even though the first batch alone need not approximate the vector $g$ in $L^2$ to constant accuracy.

\section{Two estimates for heavier tails}\label{s:heavy}

Assume $2<q<4$. We prove the two terms inside the minimum in $F$ using different procedures. One orders the two responses in the analysis of a product cutoff. The other uses an initial batch to locate concentrations of large conditional moments.

\subsection{Assigning the larger response to the second sample}

For indices $i=j(Z)$ and $j=j(Z')$ define an ordered kernel
\[
 f^{\to}=ZZ'C(X,X')\one\{i+j\le J\}
            (2\one\{i<j\}+\one\{i=j\}).
\]
Under independent $b$ sampling it has the same expectation as the truncated symmetric kernel in Section~\ref{s:fixed}. Its first projection vanishes unless $i\le J/2$. Conditional on level $i$ it equals $Z$ times a sum of the $g_j$ for $i\le j\le J-i$ with coefficients at most two. The $L^2(b)$ norm of that sum is at most $C_q 2^{-\alpha i}$ by \eqref{e:bands}. Therefore
\begin{equation}\label{e:tri}
 \E_b[(f^{\to}_1)^2]\lesssim_q
 \sum_{i\le J/2}2^{(4-q)i}\lesssim_q \ee^{-(4-q)/(q-2)}=\ee^{2-\tau}.
\end{equation}
The second side will use a different sampling law, so we do not need a corresponding bound for its unconditional projection.

Take $n$ first-round labels from $b$. For $0\le l\le J$ define
\[
 G_l(x)=\frac1n\sum_{a=1}^n C(x,X_a)Z_a\one\{j(Z_a)\le l\},
 \quad G_{-1}=0,\quad A(x)=\max_{-1\le l\le J}|G_l(x)|.
\]
We claim
\begin{equation}\label{e:max}
 \E T\lesssim_q 1+h/n,\qquad T=\sum_x b_x A(x)^2 .
\end{equation}
For the deterministic means, $\|\max_l|\E G_l|\|_2\le\sum_i\|g_i\|_2\lesssim_q1$. For fluctuations at a fixed $x$, introduce independent copies of the first sample and use Jensen to replace the means by the copy averages inside the expected squared maximum. The difference is unchanged in law on multiplying each paired summand by an independent fair sign. The triangle inequality and symmetry between the two samples now bound the result by four times
\[
 \frac1{n^2}\E\max_l\left|\sum_a\sigma_a C(x,X_a)Z_a\one\{j(Z_a)\le l\}\right|^2.
\]
Given the observations these are partial sums of independent signed terms sorted by level. The $L^2$ maximal inequality for martingales bounds this expression by $4\E_b[C(x,X)^2 Z^2]/n$. Summing over $x$ gives \eqref{e:max} by \eqref{e:row}.

For a candidate second label at $x$ with level $j\le J$, averaging $f^{\to}$ over the first sample gives $Z'$ times
\[
 B_j(x)=G_{\min(j,J-j)}(x)+G_{\min(j-1,J-j)}(x).
\]
Set $B_j=0$ above $J$. Draw $n$ new labels with density $w=\tfrac12(1+A^2/T)$, taking $w=1$ if $T=0$. Report the average of $Z'B_j(X')/w(X')$. The input choice requires no advance knowledge of the response level. Conditional on the first sample, the expectation is the empirical average of $f^{\to}_1$, and the single-draw second moment is bounded by $8T$ since $|B_j|\le2A$. By total variance, \eqref{e:tri} and \eqref{e:max}, the variance is at most
\[
 C_q(\ee^{2-\tau}/n+h/n^2).
\]
Including the truncation bias, $O_q(\ee^{-\tau}+\sqrt h/\ee)$ labels suffice in two rounds.

\subsection{Sampling where the squared kernel meets rare responses}

We next give a preliminary sampling distribution for use in Lemma~\ref{lem:gradient}. A large response at $x$ is evidence that another row $z$ with a large $C(x,z)^2$ may contribute to pair variance. We exploit this information without knowing conditional moments.

\begin{lemma}[Changing the pair variance]\label{lem:location}
For $2<q<4$, from $n$ samples drawn according to $b$ one can form a density $w\ge1/2$ such that, with probability at least $19/20$,
\[
 M(w)\lesssim_q h+h^2 n^{4/q-2}.
\]
\end{lemma}
\begin{proof}
Set
\[
 r(x)=1+\frac1{2hn}\sum_{a=1}^n C(x,X_a)^2 |Z_a|^q,\quad
 T=\sum_x b_x r(x),\quad w=\tfrac12(1+r/T).
\]
By \eqref{e:row}, $\E T\le1+\E_b|Z|^q\lesssim_q1$. We show that $\E M(r)\lesssim_q h+h^2 n^{4/q-2}$, using the formula for $M$ also for unnormalized weights. Markov's inequality for $T$ and $M(r)$ separately and $M(w)\le4T^2 M(r)$ then give the claim.

At a fixed $x$ and band $i$, let
\[
 F_i(x)=\E_b[C(x,X)^2\one\{j(Z)=i\}].
\]
From \eqref{e:row}, $F_i\le 2h$ and $F_i\lesssim_q h^2 U_i^{-q}$. A further bound is
\begin{equation}\label{e:retain}
 \E\frac{F_i(x)}{r(x)}
 \lesssim_q h U_i^{-q}+h^2\min\{1/n,U_i^{-q}\}.
\end{equation}
For $i=0$ the first term suffices. For $i\ge1$ the variables $C(x,X_a)^2\one\{j(Z_a)=i\}/(4h^2)$ belong to $[0,1]$ with common mean $F_i/(4h^2)$. The probability that their average is less than half its mean is at most $\exp(-c n F_i/h^2)$ by the multiplicative lower-tail bound. This bound follows by applying Markov's inequality to the exponential of minus the sum and using $e^{-u}\le1-(1-e^{-1})u$ on $[0,1]$. Outside the exception, $r(x)\ge c_q U_i^q F_i/h$. The exceptional contribution is at most $F_i\exp(-c n F_i/h^2)\lesssim h^2/n$. Combining with the direct bound $F_i\lesssim_q h^2 U_i^{-q}$ proves \eqref{e:retain}.

In the sum for $M(r)$, order the levels of the two independent response variables as $i\le j$, allowing a factor two for the two orders. Keep only the denominator $r(x)$ at the input with level $j$, dropping the other since $r\ge1$. The integral on the level-$i$ side is bounded by $U_i^2 F_i(x)$. The level-$j$ side contributes second moment at most $C_q U_j^{2-q}$ after applying the uniform estimate \eqref{e:retain}. Hence
\begin{align*}
 \E M(r)
 &\lesssim_q \sum_{i\ge0}U_i^2
  \sum_{j\ge i}U_j^{2-q}
  \left(hU_i^{-q}+h^2\min\{1/n,U_i^{-q}\}\right)\\
 &\lesssim_q h\sum_i U_i^{4-2q}+
 h^2\sum_i U_i^{4-q}\min\{1/n,U_i^{-q}\}
 \lesssim_q h+h^2 n^{4/q-2}.
\end{align*}
Split the last series at $U_i=n^{1/q}$. Its two tails are geometric since $2<q<4$.
\end{proof}

Use this first batch, then the two batches of Lemma~\ref{lem:gradient}. Conditional on a successful initial design, the mean squared error is at most a constant times
\[
 n^{-1}+h/n^2+h^2 n^{4/q-4}.
\]
Thus $O_q(\ee^{-2}+\sqrt h/\ee+(h/\ee)^\lambda)$ labels suffice. The initial design fails with probability at most $1/20$. With large enough constants, the conditional failure and diagonal estimation failure sum to less than $1/4$. Choosing the cheaper of the two constructions using only the known parameters proves the adaptive upper bound. The crossing of the two extra costs occurs at $h=\ee^{-\tau}$.

\section{A hidden location}\label{s:simple}

The diagonal lower bound and the $\ee^{-2}$ floor were proved in Sections~\ref{sec:diag} and~\ref{sec:axes}. For the following comparisons use the same normalization $Y=e/M$ with a common $M\ge\max(1,\sup|e|)$. In the full-activity design of Lemma~\ref{lem:family}, a variable conditional magnitude will be useful.

\smallhead{A useful design on $m$ axes.}
Let $1\le m\le h$. Choose a uniform coordinate $i\in[m]$ and a fair orientation $\eta$. Independently let
\begin{equation}\label{e:anchors}
 (A,\xi)=
 \begin{cases}
 (\beta/(1-\beta),1),&\text{with probability }1-\beta,\\
 (1,-1),&\text{with probability }\beta,
 \end{cases}\qquad \beta=1/(100k).
\end{equation}
Take $X=\eta A e_i$ with $e_i$ the coordinate vector, and residual $e=\eta\xi V_i$ for a fresh scalar $V_i$ independent of the orientation and scale. Since $\E A\xi=0$, the normal equations hold for arbitrary means $u_i=\E V_i$. For fixed conditional second moments,
\begin{equation}\label{e:axes}
 1-R_k=\text{constant}+\gamma\|u\|^2/m,\qquad \gamma\ge1/8 .
\end{equation}
Indeed distinct axes do not interact. For two rows on one axis, conditional on that axis, the coefficient inside the expected off-position projector is
$\xi_1\xi_2 A_1 A_2/(A_1^2+A_2^2+S)$, with $S$ the background energy on the axis. With probability at least $.99$ all scales are small. The ratio then equals $1/(2+N)$ for $N\sim\mathrm{Bin}(k-2,1/m)$. A negative term requires a large scale in one of the first two positions and is bounded in magnitude by $1/2$. Jensen's inequality gives expectation at least $.99/(2+k/m)-\beta\ge m/(4k)$. Multiply by $(k-1)/m$ for \eqref{e:axes}.

\smallhead{A location hidden until a large label appears.}
Take
\[
 m=\min\{h,\lfloor c_q\ee^{-\tau}\rfloor\},\qquad
 r=(32\ee m^{1/\tau})^\lambda,\qquad p=r/m .
\]
Take $c_q$ small enough that $r\le1/2$. Draw a hidden index $I$ uniformly once. Only at $I$, with probability $r$ per label, use magnitude $b=p^{-1/q}$. All other labels have magnitude $a$ with $a^2=(1-p^{1/\tau})/(1-p)$. Signs of $V_i$ at magnitude $a$ are fair. At magnitude $b$ they are fair under the null and always positive under the alternative. Orientation keeps the observed marginal unchanged. As above the moment restrictions hold. Conditional second moments are identical between the two cases for each $I$, and the constant in \eqref{e:axes} is independent of $I$ by axis symmetry. The gap is at least
\[
 \frac{r^2 b^2}{8m}=\tfrac18 m^{-1/\tau}r^{1/\lambda}=4\ee.
\]
Couple both experiments to a reference path on which the larger magnitude is never seen. The reference choices are independent of $I$. The probability of ever leaving that path is at most $nr/m$ by a union bound over the reference queries. Thus the necessary cost is
\[
 \Omega(m/r)=\Omega_q\big(\min\{\ee^{-\tau},(h/\ee)^\lambda\}\big).
\]
The factor $r^2$ in the gap arises because two independent conditional means enter the gain, whereas the cost of finding the location depends on $r$ itself.

\section{Two orthonormal bases inside a random refit}\label{s:walsh}

We now build a design that poses a different difficulty. The interaction among its responses is exactly a known dense orthogonal pairing. A rare second scale keeps the population cross moment fixed while preserving this interaction in a typical batch.

Let $m\ge2$ be a power of two, and let $W$ be the normalized Walsh matrix on the binary group of size $m$, so $W_{ij}=(-1)^{i\cdot j}/\sqrt m$. Use $B$ orthogonal blocks of dimension $m$ each, with $mB\le d$. Draw a block uniformly. In it take a uniformly selected unit vector $z$ from the list
\[
 e_1,\ldots,e_m,\quad W e_1,\ldots,W e_m .
\]
Take $X=\eta A z$, with independent fair $\eta$ and scales as in \eqref{e:anchors}. Again use $e=\eta\xi V$, where the law of $V$ depends only on the block and the list index. Thus $\E Xe=0$. An input specifies its block, basis, index, sign and scale unambiguously. Let $f_l,g_l$ be the lists of conditional means of $V$ on the two bases in block $l$. Write $S_l$ for the sum of its $2m$ conditional variances.

\begin{lemma}[Exact pairing]\label{lem:walsh}
When $k\ge256mB$, there are design constants $a_0,a_1,c,\Delta$ with $\Delta\ge1/4$ such that the expected gain of the normalized fit is
\begin{equation}\label{e:bilin}
 1-R_k=\frac1B\sum_{l=1}^B
 \left(cS_l+
 a_0\frac{\|f_l\|^2}{m}+a_1\frac{\|g_l\|^2}{m}
 +\Delta\frac{f_l^\T W g_l}{m}\right).
\end{equation}
The representation also holds without the sample-size condition, with no positive lower bound asserted then. For $B=1$ it suffices that $k\ge64m$.
\end{lemma}
\begin{proof}
Fix the number $N\ge1$ of samples in a single block, and consider its gain divided by $N$. Different blocks have orthogonal design columns supported on disjoint rows. Row orientations can be removed by simultaneously multiplying designs and responses by the corresponding signs. Conditional response noise adds the sum of its variances weighted by the expected leverages divided by $N$. By symmetry all $2m$ weights agree. Indeed the binary translations permute the first basis transitively and preserve the second up to signs. The Walsh transform interchanges the two bases. Row signs leave diagonal leverages unchanged.

For the mean part, the expected gain is a quadratic form in $f,g$. Under a signed permutation of the physical vectors taking the two lists into themselves up to signs, the same reindexing and signs act on the means. This follows by a change of coordinates on the design and a simultaneous sign change on the corresponding rows and responses. More explicitly, let $P_a$ be binary translation and $D_a$ the diagonal multiplication by $(-1)^{a\cdot i}$. Since $P_a W=W D_a$ and $D_a W=W P_a$, the form is invariant under $(P_a f,D_a g)$ and $(D_a f,P_a g)$. Each diagonal block commutes with all translations and sign matrices, and hence is scalar. The signs force all off-diagonal entries to zero and translations equalize the diagonal. If $T$ is the cross matrix, $TW^\T$ commutes with both families as well. Hence $T$ is a scalar multiple of $W$. Denote the cross coefficient in the normalization of \eqref{e:bilin} by $\Delta_N$.

To bound it, test the mean quadratic form on $f$ with independent fair signs and $g=\pm W^\T f$. These are auxiliary vectors for evaluating a quadratic form, with no moment restriction required. Averaging over $f$ gives gains whose difference is $2\Delta_N$. For every realized design, either expected gain lies in $[0,1]$ by the projector inequality and the unit second moments of all coordinates. In particular $|\Delta_N|\le1/2$.

First suppose $N\ge64m$. With probability at least $.99$ there are no large scales since $N\le k$. On that event the common scale can be removed. Let $D$ have rows $z_i^\T$ and let $D_-$ result from negating just the rows from the second basis. The two response vectors are $Df$ and $D_- f$. The first has expected gain one. The second has expected gain
\[
 \frac1N\E\tr(H D_- D_-^\T),\qquad H=\operatorname{proj}_{\mathrm{col}(D)} .
\]
Set $P=(m/N)DD^\T$. Each row has second moment matrix $I/m$, and its signed outer product with the corresponding row of $D_-$ has mean zero. Hence
\[
 \E\|D^\T D_-\|_F^2=N,\qquad
 \E\|D_-D_-^\T\|_F^2=\E\|DD^\T\|_F^2=N+N(N-1)/m .
\]
The first identity follows by summing the independent mean-zero matrices, each of squared Frobenius norm one. For the second, each distinct ordered pair has mean squared inner product $1/m$. Since $HP=P$, $\tr P=m$ and $\rank H\le m$,
\[
 \E\|H-P\|_F^2\le m(m-1)/N .
\]
Replacing $H$ by $P$ in the second gain gives $m/N$. The remaining term is bounded by Cauchy--Schwarz, giving total at most
\[
 m/N+\sqrt{m/N+(m/N)^2}<.15.
\]
Allowing the exceptional scales, $2\Delta_N\ge .99(1-.15)-.01>.8$.

Finally the gain of a block contributes with weight $N/k$. Under this weighting the common distribution of its size is $1+\mathrm{Bin}(k-1,1/B)$ after normalization. When $k\ge256mB$, its mean is at least $256m$ and its variance at most its mean, so the probability of $N<64m$ is less than $.02$ by Chebyshev. Averaging $\Delta_N$ using the lower bound $-1/2$ on exceptional sizes proves $\Delta\ge1/4$. For $B=1$ the size is exactly $k$.
\end{proof}

\subsection{The cost of a fixed list with one large direction}

We show the minimum in \eqref{e:fixed} is necessary. Take $B=1$ and $m$ a power of two comparable, up to constants depending only on $q$, to
$\min(h,\ee^{-2\tau})$. Take the constant small enough that $k\ge64m$ and
$t=16\ee m^{1/(2\tau)}\le1/2$. When this would give $m<2$, the required bound is covered by the universal $\ee^{-2}$ cost. Choose a hidden column $j$. At that coordinate of the second basis the magnitude of $V$ is $b=m^{1/q}$. At the other $2m-1$ coordinates it is
\[
 a=\sqrt{(2m-b^2)/(2m-1)}\in[1/\sqrt2,1].
\]
The second moment is one and the $q$th moment is at most $3/2$. On the first basis use the deterministic list $f=a\sqrt m\,W e_j$. On the second basis all signs are fair except at $j$, where their mean is $+t$ or $-t$, so $g=\pm bt e_j$. Orientation makes the full marginal of the observed label independent of the column and hypothesis. By \eqref{e:bilin}, the two targets, independent of $j$ within each hypothesis, differ by
\[
 2\Delta a b t/\sqrt m>2\ee .
\]
For fixed $j$ the two conditional label laws differ only at the corresponding second-basis index, with relative entropy $O(t^2)$ there. For a randomized list fixed before seeing labels, average over a common uniform $j$ and also reveal $j$ to the decoder after sampling. The expected number of hits is at most $n/m$. The relative entropy of these enlarged observations is $O(nt^2/m)$. Pinsker's inequality forces
\[
 n\gtrsim m/t^2\asymp_q \min(h^{2/q}\ee^{-2},\ee^{-2\tau}).
\]
The labels on the first basis can identify the column. This argument makes essential use of the fixed list.

\section{What can be learned from a dense pairing?}\label{s:gauss}

For the remaining terms we need quantitative control at tolerances tending to zero. We give the Gaussian comparison of Amidi~\cite{amidi}, followed by the conversion used here. Repeated probes in the Gaussian comparison read a fixed table. In the regression application this table will specify part of a law, and repeated conditional responses will be independent under that law.

\begin{lemma}[Gaussian transcript bound, Amidi~{\cite[Lemma B.3]{amidi}}]\label{lem:amidi}
A table of $M$ real entries consists of centered jointly Gaussian variables of variance one and absolute pairwise correlations at most $\mu$. Compare it with independent standard normals. For $1\le n\le M$ probes the transcript laws have distance
\[
 \TV\ \le C n\mu\sqrt{1+\log(M/n)} .
\]
For simultaneous probes the bound is $C n\mu$. Randomization is allowed.
\end{lemma}
\begin{proof}
Include the coins and fix them. Repeated reads can be supplied from memory, padding the observed list to $n$ distinct reads. The assertion is immediate for $n\mu>1/2$ or $\mu=0$. Otherwise write $G=I+H$ for the covariance submatrix on the chosen list. It satisfies $\|H\|_{\op}\le n\mu\le1/2$ and $\det G\le1$. Under the independent law $P$, the answers $a_1,\ldots,a_n$ are iid standard normals. Under the correlated law $P'$ the joint density on the set of answers producing any particular list is the ordinary density with covariance $G$ restricted to that set. These sets partition the answer space. This calculation does not condition on the event of choosing the list.

Using $G^{-1}-I=-H+HG^{-1}H$, the log density ratio gives
\[
 2\kl(P\Vert P')=\E_P[\log\det G-a^\T H a+a^\T HG^{-1}Ha]
 \le 2\E_P\|Ha\|^2.
\]
Indeed each summand $H_{ij}a_i a_j$ for $i<j$ has mean zero because the index of the $j$th read is chosen before $a_j$. For a fixed list the right side is at most $2n^2\mu^2$.

For adaptive selection, let $C$ denote the full covariance with the identity subtracted, and $i_j$ the index at step $j$. For each fixed possible index $i$ the variable $Z_i=\sum_j C_{i,i_j}a_j$ has moment generating function bounded by $\exp(\lambda^2 n\mu^2/2)$ at real $\lambda$, by successive conditioning. Thus $\E_P\exp(Z_i^2/(4n\mu^2))\le\sqrt2$ by integrating the generating function at an independent centered Gaussian argument of variance $1/(2n\mu^2)$. Since $\|Ha\|^2=\sum_{j=1}^n Z_{i_j}^2$ and the indices are distinct, Jensen gives
\[
 \exp\left(\frac{\E_P\|Ha\|^2}{4n^2\mu^2}\right)
 \le\frac1n\E_P\sum_{i=1}^M\exp\left(\frac{Z_i^2}{4n\mu^2}\right)
 \le\sqrt2 M/n .
\]
Pinsker's inequality proves the claim.
\end{proof}

\begin{lemma}[Pairing at adjustable signal]\label{lem:sine}
For $0<\rho\le1/2$, there are two distributions on pairs of sign lists $f,g\in\{-1,1\}^m$ under which
\[
 T=f^\T Wg/m,\qquad
 \E_\pm T=\pm \exp(-1)\sqrt m\sinh(\rho/\sqrt m),\qquad
 \Va_\pm(T)\le C/m.
\]
The two transcript laws of $n\le 2m$ adaptive probes of the signs have distance at most
\[
 C n\rho\sqrt{1+\log(2m/n)}/\sqrt m,
\]
or $C n\rho/\sqrt m$ for fixed lists.
\end{lemma}
\begin{proof}
Take two standard Gaussian vectors $A,B$ with cross covariance $\pm\rho W$, equivalently $B=\pm\rho W^\T A+\sqrt{1-\rho^2}\,G$ for independent standard Gaussian $G$. Given these vectors generate all signs independently once, with means $\sin A_i$ and $\sin B_j$. For standard normal variables with correlation $c$ the expected product of their sines is $\exp(-1)\sinh c$ by the cosine difference formula. This gives the stated mean since $|W_{ij}|=1/\sqrt m$.

Conditional on $A,B$, center each sign list by its mean. Expansion gives two linear parts and one bilinear part in the centered lists. Their covariances vanish, and their conditional variances are each at most $1/m$ by orthogonality of $W$, the coordinate variance bound one and $\|W\|_F^2=m$. The remaining conditional mean is
\[
 F(A,B)=m^{-1}\sin(A)^\T W\sin(B).
\]
The squared gradient is at most $2/m$ since the cosine factors are bounded by one. The full covariance has operator norm $1+\rho\le 3/2$. Thus $\Va(F)\lesssim1/m$ by the Gaussian Poincar\'e bound. To see the bound up to constants, write $(A,B)=LZ$ for standard normal $Z$, take an independent copy $Z'$, and integrate the derivative of $F(L(Z\cos t+Z'\sin t))$ over $0\le t\le\pi/2$. At each time the velocity before applying $L$ is standard normal independent of the position. Cauchy--Schwarz gives $2\Va(F)\le(\pi/2)^2\|L\|_{\op}^2\sup\|\nabla F\|^2$.

The sign observations can be simulated from the corresponding Gaussian coordinates and independent uniforms, caching each sign. For a simultaneous sign list the Gaussian list is also simultaneous. Apply Lemma~\ref{lem:amidi} with $M=2m$, $\mu=\rho/\sqrt m$ to both alternatives and use the triangle inequality through the independent Gaussian law.
\end{proof}

\subsection{A lower bound with or without adaptive choices}

If $k<64$, the two dimension terms below are covered by $\ee^{-2}$ since $h\le k$. Otherwise take $m$ to be the largest power of two at most $\min(d,k/64)$. Then $h/128\le m\le h$, $64m\le k$ and $m\le d$. If $m=1$ or $m\ee^2$ is bounded by a sufficiently large constant, the claims again follow from the $\ee^{-2}$ lower bound. In the remaining case use Lemma~\ref{lem:walsh} with one block.

Use deterministic conditional $V$ equal to the sign at the appropriate coordinate of $f,g$ drawn from Lemma~\ref{lem:sine}. The normalized residual is always a sign. Every fixed table gives exactly the same disclosures, and by \eqref{e:bilin}
\[
 1-R_k=a_0+a_1+\Delta T .
\]
A conditional label is simulated with at most one table probe. For $\rho=64\ee$ and $\ee$ sufficiently small, the two mean gains differ from the center $a_0+a_1$ by at least $4\ee$. With probability at least $11/12$ on each side the true gain is within $\ee$ of its mean, by Lemma~\ref{lem:sine} and the assumption on $m\ee^2$. Here $|\Delta|\le1/2$ as shown in Lemma~\ref{lem:walsh}. A uniformly successful estimator gives a test with success at least $2/3-1/12$ under each mixture. Thus the transcript distance is at least $1/6$.

For a fixed list this proves $n\gtrsim\sqrt m/\ee$. For adaptive choices it proves
\[
 n\gtrsim \frac{\sqrt m}{\ee\sqrt{\log(2+\ee\sqrt m)}} .
\]
For clarity, set $x=\ee\sqrt m$ and $L_x=\log(2+x)$. At $n=c\sqrt m/(\ee\sqrt{L_x})$ the distance bound is at most a constant times
$c\sqrt{(1+\log(2x\sqrt{L_x}/c))/L_x}$, below $1/6$ for small fixed $c$ uniformly for $x$ bounded away from zero. The bound is increasing in $n\le2m$ and larger budgets already satisfy the claim. This finishes the adaptive lower bound in Theorem~\ref{th:active} and the corresponding dimension lower bounds for signs.

\subsection{A hidden block for simultaneous queries below the fourth moment}

For $q\ge4$ the last minimum in \eqref{e:fixed} equals $\sqrt h/\ee$, already proved necessary. For $2<q<4$ put $B=\lfloor(1/(128\ee))^\tau\rfloor$, taking $\ee$ small so that $B\ge2$. Fix a sufficiently large constant $C_q$ for the construction below.

If $h\le C_q B$, the last minimum is at most $h/\ee$. In this range
\[
 \frac{h/\ee}{h^{2/q}\ee^{-2}}=\ee h^{1/\tau}\lesssim_q 1,\qquad
 h^{2/q}\ee^{-2}\lesssim_q\ee^{-(\tau+1)}\le\ee^{-2\tau}.
\]
Thus the large-direction lower bound from Section~\ref{s:walsh} already covers the last minimum. This comparison uses the fixed-list lower bound, since finding a hidden location alone need not be sufficiently costly.

For $h>C_q B$ choose $m$ a power of two comparable to $h/B$, with $256mB\le k$ and $mB\le d$, large enough for the fixed-signal concentration below. We prove a lower bound of order $\sqrt h\,\ee^{-\tau/2}$ in this regime.

Select a uniform hidden block. On this block take $V$ equal to $B^{1/q}$ times the sign list of Lemma~\ref{lem:sine}, now with $\rho=1/2$. On every other block $V$ is a fresh fair sign times $a$, where
\[
 a^2=\frac{1-B^{-1/\tau}}{1-1/B}\le1 .
\]
The second moment is one and the $q$th absolute moment at most two. The marginal is independent of the hidden block and signs. Formula \eqref{e:bilin} gives the gain as a common constant plus $\Delta B^{-1/\tau} T$. Indeed active conditional variances vanish, inactive conditional means vanish and all squared means and variances have fixed block sums. The mean shifts are each at least $B^{-1/\tau}/(8\exp(1))>4\ee$. Since $B^{-1/\tau}\asymp_q\ee$ and $m$ can be assumed sufficiently large, the probability of deviation by more than $\ee$ is at most $1/12$ on each side.

Given the common hidden location and a fixed input list, only probes in that block require the table. Labels elsewhere can be simulated with identical independent randomness. For $b$ listed inputs there, the distance is at most $C b/\sqrt m$ by Lemma~\ref{lem:sine}, using the trivial bound one if $b>2m$. Average over the location and the algorithm's coins. The expected number of probes in that block is $n/B$. The distance required for testing implies
\[
 n\gtrsim B\sqrt m\asymp_q \sqrt h\,\ee^{-\tau/2}.
\]
This argument allows every joint distribution on simultaneous input lists. Combining the separate lower bounds by taking a maximum, equivalent to their sum up to constants, completes Theorem~\ref{th:active}.

\section{An unlabeled pool with one label per row}\label{s:pool}

The constructions above have a finite-pool implementation. Here the public information changes. Supply the population predictor $\beta_*$ and residual scale $\sqrt L$ directly. The input law can be unknown. These two quantities cannot simply be computed from $\E XY,\E Y^2$ without the input second moment. Draw $M$ iid inputs. Each pool \emph{index} can reveal its associated response once, even when some input values coincide. Conditional on the pool the responses are independent. No other inputs need to be queried.

\begin{proposition}[A sufficient pool size]\label{p:pool}
Fix $q>2$, $k\ge2$ and sufficiently small $\ee$. Let $n$ be a sufficiently large constant multiple, depending on $q$, of the fixed or adaptive label upper bound in \eqref{e:fixed} or \eqref{e:adapt}. Set $s=\min(2,q/2)$ and $\nu=s/(s-1)$. The corresponding accuracy, success probability and round bound hold with at most $n$ paid labels if
\[
 M\ \ge\ C_q\left\{k^2/\ee+k\ee^{-\nu}
       + n^2\left(\ee^{-\nu}+kh^2/\ee\right)\right\}.
\]
The procedure uses polynomially many real arithmetic operations, draws and evaluations of fixed powers in $M,k,d,1/\ee$ at fixed $q$. The constants do not depend on the support size or its smallest mass.
\end{proposition}

\begin{proof}
First give the analyst a fictitious fresh response at every repeat of a pool index. We remove this extra access in the last step.

\smallhead{The empirical target.}
For a tuple of $k$ inputs define
\[
 \gamma(x_1,\ldots,x_k)
 =\E[\mathbf e^\T H\mathbf e/k\mid x_1,\ldots,x_k],
\]
using independent responses even for repeated inputs. Its population mean is $G=1-R_k$. Its mean $G_M$ under $k$ uniform indices with replacement is the target for the empirical calculation. We do not refit the population center or change its scale. The empirical conditional $q$th moment averaged over the pool is bounded by an absolute constant except with arbitrarily small fixed probability by Markov. Consequently every upper-bound argument for the gain still applies with changed constants. Those arguments use an upper moment bound and the projection identity for the residuals, without requiring empirical normal equations or exact unit second moment.

For the empirical error, $0\le\gamma\le k^{-1}\sum_i \E[e^2\mid x_i]$. Thus $\E \gamma^s\le2$ under independent inputs. For each fixed repetition pattern the expected value is at most one, since each index has the original marginal. The contribution to $\E|G_M-G|$ from patterns with a repeated index is at most $k(k-1)/M$, including their share of $G$. For distinct indices the complete average is the conditional expectation over a random permutation of the mean on $r=\lfloor M/k\rfloor$ disjoint groups. Unconditionally those groups are independent. Truncation at $r^{1/s}$ gives expected tail loss at most $2r^{-1/\nu}$ and standard deviation of the truncated mean at most $\sqrt2 r^{-1/\nu}$. Jensen's inequality bounds the complete average by the same error order. Thus $|G_M-G|\le\ee/8$ except with arbitrarily small fixed probability for large enough $C_q$.

\smallhead{Polynomial computation of the empirical kernel.}
Use index probabilities $p_i=1/M$, treating equal inputs as separate indices. Each of $N=\lceil C_q k^2\ee^{-2}\log(2M)\rceil$ independent empirical backgrounds of length $k-2$ gives a matrix with entries $(k-1)H_{12}(x_i,x_j)/M$ on inserting the designated pair. Use the \emph{same} background for all entries of that matrix. The fixed-background positivity proof makes each draw positive semidefinite, of trace at most $k/2$. The mean $\widehat K$ of the draws therefore satisfies
\[
 \E\|\widehat K-K\|_F^2\le k^2/(4N),
 \qquad \E\tr\widehat K=\tr K\le h
\]
conditional on the pool, where $K$ now denotes the exact empirical kernel. For the diagonal use $N$ backgrounds of length $k-1$ to average the conditional leverages. A union bound and Hoeffding's inequality give maximum entry error at most $\eta=c_q\ee$ with arbitrarily high fixed probability. At the same time $\|\widehat K-K\|_{\op}\le\eta$, $\tr\widehat K\le C h$ and the average estimated leverage is at most $C h/k$, by Markov. Increase constants before taking the union bound.

Divide $\widehat K$ by $1+\eta$ to preserve contraction on this event. Its distance to $K$ is then at most $2\eta$ in operator norm. The diagonal and quadratic target changes together are bounded by $3\eta$ times the empirical residual second moment. This costs at most $\ee/8$ for small enough $c_q$. With these replacements the trace, row and moment inequalities used in both estimators change by at most constant factors. In particular no relative approximation to a tiny proposal probability is needed. All matrices are obtained by polynomially many least-squares solves on the pool. Only the operation count is asserted for potentially ill-conditioned inputs.

\smallhead{One use of each index.}
Write $a,K,t,b,Z,C$ for the resulting estimated quantities, using the notation in \eqref{e:tilt}. Ignore the quadratic term if $t<c_q\ee$, at error at most $t\|v\|^2$ by positivity. Otherwise $b_i/p_i\lesssim_q k/\ee$ since each sampled diagonal is at most $(k-1)p_i/2$. Ignore the leverage term if $Z_{\rm lev}=\sum_i p_i a_i^\nu<c_q\ee^\nu$, using H\"older's inequality to bound it by $Z_{\rm lev}^{1/\nu}(\E |e|^{2s})^{1/s}$. Otherwise its sampling density relative to $p$ is at most $C_q\ee^{-\nu}$.

In a direction update with pilot statistic $A$ and $T=\sum_i b_i A(i)^2$, replace the mixture with
\[
 w'=\left(1-\frac T{2(1+T)}\right)w+\frac{A^2}{2(1+T)} .
\]
Use $A=\widehat g$ for Lemma~\ref{lem:gradient}, or the maximum of partial sums and $w=1$ in Section~\ref{s:heavy}. This density is at least $w/2$. The second-moment arguments use $1+T$ in place of $T$, adding only $O_q(1/n)$ to the variance. For the initial proposal in Lemma~\ref{lem:location}, $\|r\|_\infty\le1+C h\,n_0^{-1}\sum |Z_a|^q$ on its $n_0$ pilot draws, using \eqref{e:row}. This is $O_q(h)$ with arbitrarily high fixed probability. In either direction update $\|A\|_\infty$ is bounded by $C h$ times the sample mean of $|Z|/w$ under $bw$. Its conditional expectation bound uses $\E_{bw}|Z|/w=\E_b|Z|=O_q(1)$. Thus with arbitrarily high fixed probability every direction update has density at most $C_q h^2$ relative to $b$. There are only constantly many such updates.

Abort before any batch violating these caps. Along the fictitious experiment each requested index now has conditional mass at most $C_q(\ee^{-\nu}+kh^2/\ee)/M$ given previous draws, including earlier choices in the same batch. A union bound over at most $n^2$ pairs controls the probability of requesting any index twice. Up to the first repeat the actual pool experiment has exactly the same law, and the algorithm may abort on that repeat. By increasing the constants, all exceptional probabilities together can be made smaller than $1/6$. The label algorithms run at a suitable constant fraction of $\ee$ and failure probability at most $1/6$. Combining the estimates proves the claim.
\end{proof}

The pool bound is sufficient. It does not establish a minimal unlabeled budget or handle errors in the supplied center and scale. The distinction matters when $L$ is small. For confidence $1-\delta$, independent repetitions on disjoint pools and a median preserve the round bound at a factor $O(\log(2/\delta))$ in both budgets.

\end{document}